\documentclass{amsart}
\usepackage[a4paper,hmargin=0.98in,vmargin=0.94in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,lmodern,booktabs,xcolor,xurl}\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\usepackage{longtable,array,calc}

\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newtheorem{prop}[thm]{Proposition}

\title[Local information and additive covering]{Local Information and Energy Barriers in Additive Covering}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{25 December 2026\quad Preprint}
\hypersetup{pdftitle={Local Information and Energy Barriers in Additive Covering},pdfauthor={C. M. Hong},pdfsubject={Additive bases, third energy, cyclic groups, adaptive queries, digit constructions}}
\begin{document}
\begin{abstract}
We study threefold covering by translated binary digit sets lifted to a larger cyclic group. For a model with $k$ free bits per slot before translation, the sharp list size for bounded normalized third energy alone is of order $k^{1/3}$. Exact coverage is possible with a single label per translate, at unbounded cost. In two random models a local rule with bounded energy misses at least $e^{-\lambda}-o(1)$ of the group, where $\lambda$ is the mean mixed count. The bound is attained along a sequence of realizations. A related obstruction holds with adaptive queries to other digit tables. We also give a deterministic obstruction to alignment and sufficient conditions for repairing translated families of omitted targets.
Lean~4 verifies the carry calculation and selected lemmas on adaptive queries, including the realization of disjoint transcripts by one oracle.
\end{abstract}
\maketitle
\section{How much information does a covering need?}
One way to cover a large cyclic group is to solve for the low digits
first and then use labels to supply the remaining digits. If a target
has several representations downstairs, their labels can cooperate.
The question is whether this cooperation can keep each summand set
from having too many internal additive coincidences.

We study a binary model with $m=2^k$, $N=m^3$,
$R=2^{\lceil(\log_2 k)/3\rceil}$ and $H=R^3$.
A slot contains order $mR$ inputs. Each is a lower residue $z$
in a specified translate, raised to $z+Nu(z)$ modulo $NH$.
The critical size follows from $(mR)^3=NH$.
A preferred construction would cover all $NH$ targets while keeping
the three normalized energies bounded independently of $k$.

\paragraph{Main conclusions.}
Theorem~\ref{carrypair} solves the covering requirement by itself.
Proposition~\ref{sharpList} gives the sharp cost of short label lists for energy alone.
The separation persists even for labels with substantial variation.
In two random models, Theorem~\ref{localgap} gives a sharp lower bound on the missed
fraction for local rules selected with shared information.
Theorem~\ref{oraclebound} allows adaptive access to other inputs with a different
restriction on advice. For example, at mean mixed count two, these
bounds leave a fraction at least $e^{-2}-o(1)$ when the specified
energies are bounded, even though one model admits a deterministic
covering. Theorem~\ref{alignedgap} and Corollary~\ref{cycalign} test a deterministic form of coordination.
The last sections ask when one can repair a partial covering by
adding points. The unrestricted joint assignment problem stays open.
This is a finite model motivated by the square-mean problem for
integer bases \cite{SS}.

\paragraph{Notation and the problem.}
For a set $S$ in a finite abelian group, $E_3(S)$ counts ordered
pairs of triples with equal sums. It equals the average sixth power
of the absolute value of the unnormalized Fourier transform of
$1_S$. Thus $E_3^{1/6}$ is subadditive on unions, by pointwise
domination of indicators and the Fourier norm inequality.
A mixed sum uses one point from each of three labeled slots.
For each mixed triple $e$ representing $x$ modulo $N$ in least
residues, write $b_e=(\sum_{z\in e}z-x)/N$. Full coverage
in the larger cyclic group is equivalent to
\[
  \{ b_e+\sum_{z\in e}u(z)\bmod H : e\text{ represents }x\}
                  =\mathbb Z/H\mathbb Z\qquad(0\le x<N).\tag{1}\label{eq:M}
\]
A label is fixed for a given slot and point across all targets.
At the critical size, bounded energy in each slot would mean
$E_3(S)=O(NH)$. Theorem~\ref{oneside} is independent of the digit construction.

\paragraph{Two estimates for the digit construction.}
Positions are read from the least significant end. At each position
the word names a slot that chooses a free bit. Each of the two
other slots uses a table indexed by its own earlier free bits.
For any prescribed lower target one can recover the free bits in
order. Both table bits and the incoming carry are known when the
next free bit is chosen. Consequently the mixed sum is a bijection
before translation, and remains so for each fixed triple of shifts.

\begin{lem}\label{prefix}
For the word $(123)^\ell$, fill the prescribed entries independently
with fair bits. In each slot $A$ one has
$\mathbb E E_3(A)\ll(\ell+1)2^{3\ell}$ in $\mathbb Z/2^{3\ell}$.
One choice realizes this bound simultaneously for all three slots.
\end{lem}
\begin{proof}
Let $f$ be the Fourier transform divided by $2^\ell$. Then
$E_3(A)/2^{3\ell}=\sum_\chi |f(\chi)|^6$.
A character of exact order $2^j$ only sees the first $j$ bits.
If slot $A$ owns bit $j$, indexed from one, its two choices cancel.
Otherwise condition on all earlier tables. With $d$ free bits
preceding bit $j$, the coefficient is an average of $2^d$ fixed
unit phases times independent fair signs. A term in its sixth
absolute moment vanishes if any prefix occurs once. There are at
most three distinct prefixes in a surviving term, so the expected
moment is $O(2^{-3d})$. Since $3d=j+O(1)$ and the order occurs
$2^{j-1}$ times, the sum costs $O(1)$ per bit, plus one for the
trivial character. Bound the sum of the three energies by its mean.
\end{proof}

\begin{lem}\label{dyad}
For a finite nonnegative array $F$ choose one subset $I_b$ of
size $b$ for each of any distinct powers of two $b$. Then
\[
 \sum_b b\left(b^{-1}\sum_{i\in I_b}F(i)\right)^3\ll\sum_i F(i)^3 .
\]
\end{lem}
\begin{proof}
Let $f$ be the decreasing rearrangement on unit intervals, extended
by zero, and put $h(t)=t^{-1}\int_0^t f$. By monotonicity a summand
is at most $2\int_{b/2}^b h^3$. These intervals have disjoint interiors.
The boundary terms $th^3$ vanish at zero and infinity.
Integrating by parts and using $th'=f-h$ gives
$\int h^3=(3/2)\int h^2f$. Apply H\"older and divide by
$(\int h^3)^{2/3}$ unless $F$ vanishes.
\end{proof}
For example, apply the lemma to the squared Fourier coefficients
of the uniform probability on a slot $S$. If its projection modulo
$8^j$ takes at most $2^j$ values, orthogonality on the $8^j$
characters gives a mean at least $2^{-j}$, the collision probability
bound. Each such scale contributes at least one on the left.
When $|S|^3$ is comparable to the group order, the right side is
comparable to $E_3(S)/|S|^3$.

\section{Deterministic upper labels and the cost of short lists}

We separate the two demands in \eqref{eq:M}. A duplicate of just one family
of lower translates always suffices for coverage in the binary system
below. The same positions admit bounded normalized energies by using
longer lists of labels, without a coverage guarantee. There is a
quantitative obstruction to interpolating between the two assignments
by changing only a small part of the first one.

Throughout this part put
\[
 m=2^k,\quad N=m^3,\quad t=\lceil(\log_2 k)/3\rceil,\quad
 R=2^t,\quad H=R^3,\quad G=\mathbb Z/(NH)\mathbb Z .
\]
Thus $k\le H<8k$. A lower input $z\in[0,N)$ receives the point
$z+Nu(z)$ in $G$, with $u(z)\in\mathbb Z/H\mathbb Z$. We use
injective lower positions within each slot. The energy ratio of a
slot $S$ is $K_3(S)=E_3(S)/|S|^3$.

\begin{thm}[One duplicate family absorbs all carries]\label{carrypair}
For every sufficiently large $k$ there are three slots of respective
sizes $mR,2mR,mR$ and a deterministic labeling satisfying \eqref{eq:M}.
The mixed count modulo $N$ is exactly $2H$ at every target.
In $G$ every mixed count is between one and four.
The lower positions $S_i^0$ may be chosen with
\[
             \frac{N E_3(S_i^0)}{|S_i^0|^6}=O(1)                 \tag{2}\label{eq:N}
\]
in all three slots. With these positions the displayed labeling
has $K_3(S_i)=\Theta(k)$ in every slot.
\end{thm}
\begin{proof}
\emph{1. A free terminal block.}
Use the digit word $(123)^{k-3}222333111$.
At the final three levels prescribe zero in slots two and three.
All three sets $A_i$ have $m$ elements and give unique mixed
representations modulo $N$. The first is invariant under $N/8$,
and the other two lie in $[0,N/8)$. There are choices with
$E_3(A_i)\ll kN$. Indeed the expected contribution through the
first $3(k-3)$ levels is $O(k)$ by the proof of Lemma~\ref{prefix}. The
energy for the projected prefix sets is therefore $O(k(m/8)^3)$
for some simultaneous choice. Any collision at full size projects
to a prefix collision, which has at most $8^6$ lifts. This suffices
regardless of the terminal tables.

\emph{2. Shifts.}
Choose $R$ disjoint translates in each slot, using shifts in
$[0,N/8)$ and taking least residues. Each triple of translates
still gives a mixed bijection. To see that \eqref{eq:N} can be imposed, first
choose independent uniform shifts. The probability of any overlap
is $O(R^2m^2/N)=o(1)$. Count labeled energy before conditioning.
If a shift occurs just once among the six entries, the conditional
probability of equality is at most $8/N$. Otherwise there are
$O(R^3)$ label patterns, each with at most $E_3(A_i)$ collisions,
by Cauchy--Schwarz for a representation function and its translate.
Thus the expected energy is
\[
 O((mR)^6/N+R^3 kN)=O((mR)^6/N).
\]
Take a simultaneous good choice. The second slot is doubled by
adding a copy shifted by $T=N/4$. The two parts are disjoint,
and the sixth-root triangle inequality preserves \eqref{eq:N}. All choices
may be made deterministically, for example by finite minimization
of the sum of costs among admissible tables and shifts. No fast
algorithm is claimed for this minimization.

\emph{3. The labels.}
Give translates indexed by $a,b,c\in[0,R)$ upper labels
$a,Rb,R^2c$ respectively. Give the duplicate of the middle translate
label $Rb-1$ modulo $H$. For a fixed lower target $x$, let
$(z_1,z_2,z_3)$ be its unique solution in the original triple of
translates. Write $z_1+z_2+z_3=x+eN$. We have $e\in\{0,1\}$
since $z_2,z_3<N/4$. In the duplicate triple the solution is
\[
           ((z_1-T)\bmod N,\ z_2+T,\ z_3).
\]
Its carry $e'$ is $e+1_{z_1<T}$ and is still at most one since
the new sum is less than $2N$. The two upper outputs are
$s+e$ and $s-1+e'$ with $s=a+Rb+R^2c$. If $e=0$ the first
works, and if $e=1$ the second works. As $s$ ranges once through
the upper group, each requested value is hit at least once. It
can occur only from the two choices at $s$ itself, the first
choice at $s-1$ or the second at $s+1$. This proves the count
claims. Projection bounds full energy above by lower energy, giving
$K_3(S_i)\ll H$. The next theorem gives the reverse order.
\end{proof}

\begin{thm}[A restriction on labels within a translate]\label{lists}
In any one slot let the lower positions be disjoint translates
of digit tables for the word of Theorem~\ref{carrypair}. The tables need not
be identical. Split each translate into groups according to the
first $3s$ binary digits, starting with the least significant,
$0\le s\le k-3$. Suppose lists $P_g$ of upper labels retain a
fraction $\rho$ of the slot altogether, where an input in group
$g$ is retained when its label belongs to $P_g$. If
$|P_g+P_{g'}+P_{g''}|\le D$ for every three groups, including
repetitions, then
\[
        K_3(S)\gg (k-s)\rho^6/D .                             \tag{3}\label{eq:O}
\]
In particular lists of length $L$ permit $D=L^3$. For lists in
translates of a common progression of length $L$ one can use
$D=3L$. The constants are absolute.
\end{thm}
\begin{proof}
Put $m_0=2^{k-s}$, $N_0=m_0^3$. Every group has $m_0$ inputs.
Write its lower coordinates as $r_g+2^{3s}v$ with common
remainder $r_g$ and $0\le v<N_0$. Give each retained $v$ mass
$1/m_0$ in the cyclic group of order $N_0$, producing a measure
$\nu_g$ of total mass $\rho_g$. For $0\le j\le k-s-3$ these
positions occupy at most $2^j$ residues modulo $2^{3j}$. This
follows from the next $j$ rounds of free digits. Translation
does not change the count, since the carry from the fixed prefix
is the same throughout a group.

Let $F(\chi)$ be the group average of $|\widehat\nu_g(\chi)|^2$.
On the $2^{3j}$ characters of order dividing $2^{3j}$ its mean
is at least $2^{-j}\operatorname{avg}_g\rho_g^2\ge2^{-j}\rho^2$
by orthogonality and Cauchy--Schwarz. The rearrangement inequality
in the proof of Lemma~\ref{dyad}, applied to the nonnegative numbers
$F(\chi)$, gives
\[
           \sum_\chi F(\chi)^3\gg (k-s)\rho^6 .
\]
Indeed each of the $k-s-2$ separated sizes contributes at least
$\rho^6$ and $k-s\ge3$. By Parseval the mean number of lower
collisions using the same ordered triple of groups on the two
sides is $m_0^6\sum F^3/N_0$. This average includes all triples
of groups independently and uniformly, including repeats.

For a fixed group triple, each lower residue splits into at most
$3D$ final sums since the carry has at most three values. Hence
at least a fraction $1/(3D)$ of these collisions remain by
Cauchy--Schwarz. Counts for distinct ordered group triples are
disjoint as ordered pairs of input triples. If there are $J$
groups, multiply by $J^3$ and divide by $(Jm_0)^3$ to obtain \eqref{eq:O}.
\end{proof}

In Theorem~\ref{carrypair} take $s=0$ and singleton lists. More generally,
a bounded-energy revision of any assignment constant on each
translate must change all but an $O(k^{-1/6})$ fraction of its
labels in each slot. Even an arbitrary rule based on the translate
and the first $3s$ digits requires $k-s=O(1)$ for bounded energy
if it always uses a single predicted label.

\begin{prop}[Sharp list length for energy alone]\label{sharpList}
Fix the lower positions satisfying \eqref{eq:N} in Theorem~\ref{carrypair}. Among
assignments using at most $L$ upper labels in each translate,
$1\le L\le H$, the minimum possible $K_3$ in each slot has order
$1+k/L^3$. Coverage is not imposed here.
\end{prop}
\begin{proof}
The lower bound is \eqref{eq:O} and the diagonal count. For the upper
bound use independent lists of $L$ independent uniform entries
per translate, with repetition allowed. Choose one entry
independently at each point conditional on the lists. Write $J$
for the number of translates and $n=mJ$. At frequency $r$ modulo
$NH$ with $H\nmid r$, put
\[
 f_g(r)=m^{-1}\sum_{z\in g}\exp(2\pi i r z/(NH)).
\]
The conditional mean of the normalized coefficient is
$J^{-1}\sum_g f_g(r) X_g(r)$, where $X_g$ is the average of
the $L$ independent phases from the list. These variables are
independent across groups, centered, with sixth moment $O(L^{-3})$
by the singleton-index calculation of Lemma~\ref{prefix}. Conditional on
the lists, the remainder is an average of $n$ independent centered
variables bounded by two, hence has sixth moment $O(n^{-3})$.

All groups in the slot are cyclic translates of the same lower
table, but their least representatives can wrap. We therefore
keep the different $f_g$. Expanding the sixth moment of the
conditional mean gives
\[
 \mathbb E\left|J^{-1}\sum_g f_g(r) X_g(r)\right|^6
 \ll J^{-3}L^{-3}\operatorname{avg}_g |f_g(r)|^6.
\]
Only patterns without a singleton survive. For each such pattern
H\"older bounds the phase expectation by $O(L^{-3})$, and the
arithmetic-geometric mean inequality bounds the product of six
absolute coefficients by the average of their sixth powers.
Summing over $r$ gives $\sum_r|f_g(r)|^6\le NH E_3(A_i)/m^6
\ll Hk$ by projection. The frequencies divisible by $H$ contribute
$O(1)$ by \eqref{eq:N}. The total sixth-power sum is therefore
$O(1+NH/n^3+Hk/(JL)^3)=O(1+k/L^3)$, as $J=R$ or $2R$.
Multiplication by $n^3/(NH)=O(1)$ finishes the proof.
\end{proof}

The upper bound can also be attained by conditional expectations.
First expose list entries, then point choices. The objective is a
finite energy count. Each term in its expansion involves at most
six point choices and six selected list entries, so its conditional
expectation can be calculated by finite enumeration treating repeated
indices as the same random variable. At each step choose a value
no worse than the current average.

\section{What information must the labels use?}

Put $m=2^k$, $N=m^3$, $t=\lceil(\log_2 k)/3\rceil$, $R=2^t$,
$H=R^3$ and $G=\mathbb Z/(NH)$. Write $K_i$ for the ratio
$E_3(S_i)/|S_i|^3$ after labeling, and $Z$ for the fraction of $G$
missed by the mixed sum. A list bounds the number of different
labels in a translate. It does not measure how the choices in
different translates are coordinated. We separate these issues.

\begin{prop}[Late variation with exact coverage]\label{latebits}
One can preserve all counts of Theorem~\ref{carrypair} up to a permutation
of the targets and preserve \eqref{eq:N}, making each translate use
$\Theta(R)$ labels. In fact, after fixing the first $3s$ lower bits
for any $s\le k/2$, no single label has conditional frequency
more than $C/R$ in any nonempty group. Nevertheless $K_i=\Theta(k)$.
\end{prop}
\begin{proof}
Multiply every full point by the odd unit $a=R+1$. A point $z+Nu$
now has lower position $az\bmod N$ and label
\[
             au+\lfloor az/N\rfloor\bmod H.
\]
This is a new assignment on the dilated lower sets. Lower positions
remain injective and the lower translates are still translates.
Odd multiplication preserves the binary branching rule because
it permutes residues compatibly at successive levels. Counts and
energies are preserved in both groups. Each old label is constant
on its translate, so there are at most $R+1$ possibilities.

Here is a simultaneous choice ensuring the frequency assertion.
Use independent prescribed bits up to round $k-3$ as in Theorem~\ref{carrypair}. In each slot, conditional on the first $3\lfloor k/2\rfloor$
levels, the remaining subtrees of distinct free prefixes are
independent. For the following estimate expose instead the first
$3b$ levels, $b=k-3-t$. In a subgroup of inputs with any fixed
$s$-round prefix, $s\le k/2$, there are $2^{b-s}$ such subtrees.
For each of the $2^t$ strings in the last $t$ bit positions
\emph{before} the terminal nine bits, the expected proportion
inside each subtree is $2^{-t}$. To see this, follow a uniformly
chosen leaf. Each free bit is fair and every prescribed bit uses
a fresh fair table entry. The proportions are independent,
bounded by one, and have this common mean. The exponential
bounded-differences inequality bounds the probability of an
average above $2/R$ by $\exp(-2\cdot 2^{b-s}/R^2)$. A union bound
over slots, strings and prefixes still tends to zero. The energy
choice in Theorem~\ref{carrypair} has probability bounded below after increasing its
constant, so the two requirements coexist.

An interval of length $N/a$ on the circle meets at most
$2^9+2$ cells with specified top $9+t$ bits. Each such cell has
mass at most $2/R$ in the conditional distribution just estimated.
This holds after translating the interval as well. Fixing the
transformed prefix fixes exactly one old prefix. The intervals
defining the floor therefore give the claimed bound.
\end{proof}

These lists lie in short intervals. The next result treats arbitrary
lists, including ones whose triple sumsets are large. It even allows
a label to read a whole random subtree and to coordinate all the
copies of that subtree.

\paragraph{Two ensembles.}
Use either of the following random lower systems.
\begin{enumerate}
\item[(i)] Use $(123)^k$ with independent fair prescribed bits.
Take $J_i\asymp R$ independent uniform cyclic shifts in slot $i$.
\item[(ii)] Use the word and shifts of Theorem~\ref{carrypair}, with independent
fair prescribed bits except for the prescribed zeros at the last
three positions. Start with $R$ independent shifts per slot
uniform on $[0,N/8)$ and duplicate the second slot by $N/4$.
Thus $(J_1,J_2,J_3)=(R,2R,R)$.
\end{enumerate}
In either case let $\lambda=J_1J_2J_3/H$. The implied bounds on
the ratios $J_i/R$ are fixed. Work with indexed inputs until
disjointness is imposed. The probability of overlap within a
slot tends to zero by the shift argument of Theorem~\ref{carrypair}. In (ii) the
duplicated half is separated by its interval.

\paragraph{Local information and shared information.}
Cut after $s=k-d$ rounds, $d\ge4$. Expose the shifts and all
tables through the cut. Below each of the $2^s$ free prefixes in
each slot there is an independent suffix table, called a tree.
A local rule can use the exposed data, the entire tree of its
input and the input and translate indices. It may assign all
labels for that tree together, across every translate. The
rule can read the actual lower integer, including all its
prescribed digits. Before exposing the trees, specify a menu of
such rules. After seeing \emph{all} the trees one can choose any
one rule from the menu. Thus $b$ shared bits allow up to $2^b$
candidate rules. Private randomness independent of the tables
may be fixed in advance.

\begin{thm}[Sharp omission bound for local assignments]\label{localgap}
Fix $K<\infty$ and $\eta>0$. There are a fixed cut depth
$d=d(K,\eta)$ and a constant $c>0$ such that, for any menu
of at most $\exp(cm)$ rules as above, with probability tending
to one every choice with $K_i\le K$ in all slots satisfies
\[
                        Z\ge e^{-\lambda}-\eta .                 \tag{4}\label{eq:R}
\]
Two bounded slots suffice. More quantitatively, for
$d\to\infty$, $s=k-d\ge k/2$ and menus of size
$\exp(o(2^s))$, the simultaneous bound is
\[
 Z\ \ge\ e^{-\lambda}
       -O\big((K_1 K_2)^{1/3}d^{-2/3}\big)-o(1) .              \tag{5}\label{eq:S}
\]
The two slots can be chosen arbitrarily. At list length $R$
there are local assignments with bounded energies and
$Z=e^{-\lambda}+o(1)$ along a sequence of realizations in each
ensemble. In (ii) the same lower sets also admit the exact
assignment of Theorem~\ref{carrypair}.
\end{thm}

The guarantee is over random tables and shifts, for each
prearranged menu. It does not quantify over all menus after the
draw. In particular, it gives no impossibility theorem for a
centrally computed labeling with unrestricted access to the data.

\begin{proof}
We give details of the spectral estimate, the independence used
for the omission bound and the reverse construction separately.

\medskip\noindent
\emph{1. A uniform bound on concentrations of frequencies.}
Write $a=2^d$, $Q=a^3$, $P=2^{3s}$, so $N=PQ$. A group $g$
consists of one translate and one free prefix in one slot.
Its $a$ points have a common residue $r_g$ modulo $P$.
Remove $r_g$ and divide by $P$ to get points
$v+Qu$ in $L=\mathbb Z/(QH)$ with $0\le v<Q$.
This step uses the actual shifted lower positions. Let $\nu_g$
be their probability measure. Suppress the slot index for now and
define, for characters indexed by $r\bmod QH$,
\[
 F(r)=\operatorname{avg}_g|\widehat\nu_g(r)|^2,\qquad
 M_h=\max_{r\equiv h\bmod H} F(r)\quad (h\bmod H).
\]
Use unnormalized Fourier sums of probability masses. Count only
collisions having the same three group indices in the same order
on each side. By inversion the average count over group triples
is $a^6\sum_r F(r)^3/(QH)$. Multiplying by the cube of the
number of groups and dividing by the cube of the slot size gives
\[
                       \sum_r F(r)^3\le H K_i.                \tag{6}\label{eq:T}
\]
Disjointness is used here to identify index counts with set counts.

Choose a maximizing frequency $r_h$. For $0\le j\le d-3$,
average $F$ on the $8^j$ frequencies
$r_h+\ell QH/8^j$, $0\le\ell<8^j$. These belong to the same
residue class modulo $H$. For each group, orthogonality gives
the sum of the squared absolute masses of the measure modulated
by $r_h$ on residue classes modulo $8^j$. There are at most
$2^j$ nonempty classes, by the next $j$ free digits. Thus the
average is at least $2^{-j}M_h$ by Cauchy--Schwarz, including
complex phases. The rearrangement inequality of Lemma~\ref{dyad}, applied
separately in each frequency class as in Theorem~\ref{lists}, gives
\[
        (d-2)\sum_h M_h^3\ll \sum_r F(r)^3\le H K_i .           \tag{7}\label{eq:U}
\]
The modulation is important. The peak can be at a different
frequency for every $h$.

\medskip\noindent
\emph{2. Replace the random trees by their mean measures.}
Condition on the exposed data. For a single rule put
$\mu_g=\mathbb E\nu_g$ and
$B_i(r)=\operatorname{avg}_g|\widehat\mu_g(r)|^2$.
The lower marginal of $\mu_g$ has mass at most $8/Q$ at each
$v$. A uniform leaf has independent fair digits except at most
three prescribed zeros, and the prefix and shift induce a fixed
translation of the suffix modulo $Q$. Consequently
\[
                   \sum_{r\equiv h\bmod H}B_i(r)\le8.         \tag{8}\label{eq:V}
\]
Indeed, for each $g$ sum the squares by Parseval in the $Q$
lower positions after modulating by $h$. The absolute mass
at each position is bounded by its lower marginal.

For a given frequency, $F$ averages $2^s$ independent numbers
in $[0,1]$ after averaging over the translates of each tree.
By Jensen, $B_i\le\mathbb E F$. Except on a set of conditional
probability at most $3QH\exp(-2\tau^2 2^s)$, for all slots
and frequencies $B_i(r)\le F_i(r)+\tau$. Thus for
$B_i^*(h)=\max_{r\equiv h\bmod H} B_i(r)$, on disjoint realizations
outside this exceptional set,
\[
             H^{-1}\sum_h B_i^*(h)^3\ll K_i/d+\tau^3.          \tag{9}\label{eq:W}
\]
No upper bound on the energy of the mean measure was assumed.

\medskip\noindent
\emph{3. The output of one triple of groups.}
Fix three groups $g_1,g_2,g_3$ from the three slots. For a given
lower suffix target $y\bmod Q$, solve in their three trees.
Their lower sets give a bijection onto $\mathbb Z/Q$ under
addition, including the fixed translations. Write $p_y(u)$ for
the probability of the final upper output $u$ in this experiment.
The carry from adding the three fixed residues is a fixed
translation of the target. Up to that translation,
\[
 p_y(u)=Q(\mu_{g_1}*\mu_{g_2}*\mu_{g_3})(y+Qu).
\]
For each draw the convolution of the three empirical measures
puts mass $1/Q$ on the unique output above each $y$. Independence
between slots factors its expectation. Averaging also over
independently uniform groups and applying Parseval gives
\[
 \begin{aligned}
 \mathcal C&=\mathbb E_{g_1,g_2,g_3,y}\sum_u p_y(u)^2
       =H^{-1}\sum_r B_1(r)B_2(r)B_3(r)\\
 &\le 8H^{-1}\sum_h B_1^*(h)B_2^*(h)
 \ll (K_1/d+\tau^3)^{1/3}(K_2/d+\tau^3)^{1/3}.
 \end{aligned}                                                \tag{10}\label{eq:X}
\]
Here \eqref{eq:V} was used in slot three, followed by H\"older and \eqref{eq:W}.
When the original lower target $x$ and the translate triple
are uniform, this is exactly the required group average. For
each translate triple the low target residue selects the three
prefixes bijectively, and the remaining quotient is uniform.

\medskip\noindent
\emph{4. Independence at one target.}
Join each original translate triple to its duplicate in (ii).
Call these pairs bundles, using singleton bundles in (i).
Call a lower prefix target bad if two distinct bundles use
the same tree in any one slot. This depends only on exposed
data. For two different original index triples, their shift
sums modulo $P$ are independent uniform residues. Condition on
all but the two different shifts in a slot where they differ.
This works also on $[0,N/8)$ since $P$ divides $N/8$.
The prefix bijection gives coincidence probability $2^{-s}$
per slot. The expected bad fraction $\beta$ is $O(H^2 2^{-s})$,
so $\beta=o(1)$ with probability tending to one. Duplicates use
the same prefixes since $P$ divides $N/4$.

For each good $x$ and each upper value $u$, the events of hitting
$u$ from different bundles are independent, conditional on the
exposed data. Within a bundle no independence is required.
Let $p_e(x,u)$ be the single-triple probabilities from Step 3,
and $q_b(x,u)$ the union probability in bundle $b$. Since
$q_b\le\sum_{e\in b}p_e$ and $|b|\le2$, the miss probability
is at least
\[
 \prod_b(1-q_b)
 \ge \exp\big(-\textstyle\sum_e p_e\big)-\sum_e p_e^2 .
\]
This is the zero-count case of Poisson approximation for
independent indicators (compare Le Cam \cite{LeCam}). For the
one-sided estimate here, replace the factors $1-q_b$ one at a time by $e^{-q_b}$.
All other factors are in $[0,1]$, so the increase at each step
is at most $q_b^2/2\le\sum_{e\in b}p_e^2$. The resulting product
is at least $\exp(-\sum_e p_e)$. For a bad target subtract one
from the right side, making the inequality automatic. We can
therefore average over the full target space.
The mean of $\sum_e p_e$ over all $(x,u)$ is $\lambda$ and that
of $\sum_e p_e^2$ is $\lambda\mathcal C$. Jensen therefore gives
$\mathbb E Z\ge e^{-\lambda}-\beta-\lambda\mathcal C$.

\medskip\noindent
\emph{5. Uniformity over the menu.}
Replacing one tree changes at most $2^{-s}$ of the indexed
inputs in its slot. At most $\lambda NH\,2^{-s}$ mixed triples
move, changing the covered fraction by at most $\lambda 2^{-s}$.
The conditional lower tail at distance $\tau$ for $Z$ is at most
$\exp(-2\tau^2 2^s/(3\lambda^2))$. Both concentration estimates
used here follow by exposing independent trees in turn. A
martingale increment of conditional range length $b$ has
conditional exponential moment at most $\exp(t^2b^2/8)$ at $t$.
For this inequality the log moment generating function has
second derivative a tilted variance at most $b^2/4$, and value
and derivative zero at zero. Multiply the bounds and optimize
in $t$. For Step 2 take $2^s$ ranges of length $2^{-s}$.
For $Z$ take $3\cdot2^s$ ranges of length $\lambda 2^{-s}$.

For \eqref{eq:R}, choose $d$ large and then $\tau$ small in \eqref{eq:X}.
A union bound permits $\exp(cm)$ rules for sufficiently small
$c>0$ since $2^s=m/2^d$. For \eqref{eq:S}, take $\tau=o(1)$ slowly
enough to absorb the menu and $QH$. One detail when the energies
are very unequal is that $B_i^*(h)\le1$, so the cube-root factors
in \eqref{eq:X} may each be capped at a constant before expanding the
error. This gives \eqref{eq:S}. Equations \eqref{eq:W} and \eqref{eq:X} compare deterministic
conditional quantities to the energies of the realized rules
on the same high-probability event. We have not conditioned the
independent trees on good realized energies.

\medskip\noindent
\emph{6. Attainment with short lists.}
Give each translate a list of $R$ independent uniform labels,
with replacement. Each point independently samples its list.
All random seeds can be chosen before drawing the trees. The
energy estimate of Proposition~\ref{sharpList} applies on the lower choices satisfying
\eqref{eq:N} and $E_3(A_i)=O(kN)$. These have probability bounded below,
by Theorem~\ref{carrypair} or its shift argument without duplication.

Fix the lower data. For a good $x$, condition also on the lists.
The outputs of different bundles are independent, since their
point choices are disjoint. For one triple let $p_e$ now denote
its conditional probability at a fixed $(x,u)$. Over the lists,
$\mathbb E p_e=1/H$ and
\[
                 \mathbb E p_e^2\le H^{-2}+(HR^3)^{-1}.
\]
In two samplings all three indices agree with probability $R^{-3}$.
Otherwise at least one fresh independent list entry on each side
makes the two sums independent. For distinct triples
$\mathbb E p_e p_f=H^{-2}$, since in a differing slot their
lists are independent. Thus $\sum p_e$ has variance at most
$\lambda/R^3$. In a double bundle the expected probability of
a double hit is $H^{-2}$, by the two independent middle lists
even when the point choices elsewhere are shared. Replacing
$\sum q_b$ by $\sum p_e$ therefore costs $O(H^{-1})$ in mean.
The product estimate in Step 4 in absolute value, and the
Lipschitz bound for $e^{-x}$ on $x\ge0$, now give
$\mathbb E Z=e^{-\lambda}+o(1)$ including bad prefixes.

For concentration conditional on the lower data, changing one
list entry affects at most the fraction $1/J_i$ of triples, but
this crude estimate is unnecessary. Expose one \emph{entire}
list together with its point choices at a time. The sum of
squared ranges is at most $\lambda^2\sum_i 1/J_i=o(1)$.
Thus the omission estimate holds with probability tending to one.
The conditional energy bounds and Markov's inequality allow a
simultaneous bounded-energy choice. This proves attainment.
\end{proof}

\paragraph{A consequence for postprocessing.}
With fixed $\lambda$ the gap to $O(mR)$ holes is of constant
density in these ensembles. A change to one point moves at most
$O((mR)^2)$ triples. Thus after a bounded-energy local assignment,
even a globally chosen revision of $o(mR)$ points cannot attain
that threshold with high probability. This counts arbitrary
revisions, including additions and deletions, as long as the
three slot sizes stay $O(mR)$. It does not constrain a global
revision of a positive fraction of the inputs.

\section{Global coordination by adaptive queries}

The preceding local bound allows a public choice among many
rules. A different model lets each output consult other trees
of its own choosing. We test it at the same multiplicity and
energy scale. We continue with ensembles (i) and (ii) of Theorem~\ref{localgap}.
For a cut after $s$ rounds, a query reveals an entire remaining
tree for a specified slot and prefix, including all of its table
entries. One choice can depend on the answers to earlier ones.

\begin{thm}[Adaptive queries]\label{oraclebound}
Let $0<\epsilon<1/2$, $d=\lfloor\sqrt k\rfloor$, $s=k-d$,
and $m=2^k$. Make all shifts, all tables through the cut and
even the entire first-slot table public. Fix a procedure that
computes the output of each group (one translate and one prefix)
using this information and at most $m^{1/2-\epsilon}$ queries to
trees of slots two and three. Include the input's own tree if
needed. The procedure may be different for each group and may
use shared randomness independent of the data. There is no
additional data-dependent advice. Then for any fixed $K,\eta>0$,
\[
 \Pr\{K_2\le K,\ Z< e^{-\lambda}-\eta\}=o(1).
\]
Here $K_2$ is the \emph{slot-two third energy ratio} of Theorem~\ref{localgap}.
One may replace $K_2$ by $\min_i K_i$ in both assertions,
without moving the duplicate family or changing what is public. More precisely, with probability tending to one,
\[
                 Z\ge e^{-\lambda}-O((K_2/d)^{1/3})-o(1).
                                                               \tag{11}\label{eq:AA}
\]
In particular, for each fixed $K$, with probability $1-o(1)$
the following implication holds. If $K_2\le K$, a positive
fraction of the lower fibers are defective. With $n=mR$ the
holes then cannot lie in an exceptional set
of the form in Corollary~\ref{templatebatch}, or be eliminated
by changing $o(n)$ labels.
\end{thm}

The statement is about each algorithm fixed before the draw.
The algorithm may process any public data without restriction.
A data structure depending on hidden trees must count the queries
used to produce its answers. An unrestricted optimization of the
entire assignment is outside this model.
In particular the oracle is read-only. There is no persistent
state from other runs supplied for free. A run using a previously
computed answer is charged for the hidden trees needed to obtain
it. The analysis below does not give the algorithm any disclosures.
By a sublinear change we mean changing $o(mR)$ indexed labels.

\begin{proof}
Put $M=2^s$, $Q=8^d$, $P=M^3$ and $D_{\rm qry}=\lceil m^{1/2-\epsilon}\rceil+1$.
Thus $D_{\rm qry}/\sqrt M=m^{-\epsilon+o(1)}$. Any factor fixed polynomial
in $k$ or $Q$ is $m^{o(1)}$. Fix the independent random seeds.
A group computation always returns its lifted empirical measure
as well as its labels, so allow the extra query for its own tree.

\medskip\noindent
\emph{1. Distribution of two query origins.}
An origin is a slot and a prefix. For a random lower target
residue modulo $P$, each original translate triple selects one
origin in each slot. In a single triple different slots select
independent uniform prefixes. We show that for two distinct
original triples, in any two slots (possibly the same), the
law $p_{uv}$ of their two prefixes satisfies
\[
                         M^2\sum_{u,v}p_{uv}^2\le k^{10}          \tag{12}\label{eq:AB}
\]
simultaneously with probability tending to one over the exposed
prefix tables and shifts. A duplicate is counted together with
its original.

Write $A_i^0$ for the unshifted prefix sets in $\mathbb Z/P$.
With probability tending to one their third energies are at most
$k^2M^3$ by the random table estimate of Lemma~\ref{prefix} and Markov.
Fix such tables. For any slot let $S$ be the sum of the other
two prefix sets. Its $M^2$ sums are distinct by the prefix
bijection. For indicator transforms $f,g$ of the other sets,
with dual probability,
\[
 E_2(S)=\int |fg|^4\le M^2\int |fg|^3
       \le M^2\|f\|_6^3\|g\|_6^3\le k^2M^5 .
\]
Here $E_2$ counts pairs of pairs with equal sum. Fixing a
prefix in the specified slot restricts the target to a translate
of $S$. For two triples the relative shift is uniform modulo
$P$, since they differ in some translate index. For their
two sets $S,S'$ the mean squared intersection under this shift
is at most $\sqrt{E_2(S)E_2(S')}/P$ by summing the squares of
the cross-correlation and using Cauchy--Schwarz. Divide by $P^2$
to bound $\mathbb E p_{uv}^2\le k^2/M^4$. There are $O(k^2)$
pairs of original triples and nine slot choices. Markov and a
union bound give \eqref{eq:AB}. This calculation precedes all choices
of queries. It is valid even for procedures that use the shifts
when selecting whom to query.

\medskip\noindent
\emph{2. Reveal heavily used trees.}
The probability of querying a coordinate is its revealment
in the terminology of Schramm and Steif \cite{SchrammSteif}.
Here a coordinate is an entire hidden tree. We use the individual
query probabilities to bound intersections between runs.
Condition on the public data and \eqref{eq:AB}. A random computation
chooses one of the three slots uniformly, then a uniform group
in that slot. Its random input is drawn from the current
conditional law of the remaining tables. If a hidden tree is
queried with probability greater than $\delta=M^{-1/2}$ by
this computation, expose that tree. Recompute the probabilities
and repeat, using a fixed order to resolve ties. This is an
analysis of the distribution, with no efficiency requirement.

Under any exposure history, the remaining trees retain their
product law. Indeed the next tree's identity is determined by
information already exposed. Let $J$ be the number exposed.
Run the same randomly chosen group algorithm on the full sample,
including queries whose answers have been exposed by the analysis.
At each disclosure the conditional probability that this run
reads the selected tree exceeds $\delta$. By summing conditional
expectations, $\delta\mathbb E J\le D_{\rm qry}$, because the run reads at
most $D_{\rm qry}$ distinct trees. Hence with probability tending to one
$J/M\le m^{-\epsilon/2}$. Fix such a terminal history.

More explicitly, let $v_j$ denote the $j$th disclosure, when
it exists, and let $A$ be the set read by the independent
uniform group on the original sample. Conditional on the
history before step $j$, both the decision to continue and the
next index are known. The group index has not entered this
history. Thus
\[
 \delta\sum_{j=1}^{2M}\Pr(J\ge j)
 \le \sum_{j=1}^{2M}\Pr(J\ge j,\ v_j\in A)
 \le \mathbb E |A|.
\]
The stopping decision imposes no further test on unexposed
values. In particular there is no conditioning here on energy,
on disjointness of translates or on successful coverage.

For a group $g$ let $q_{gv}$ be the probability that it reads
remaining tree $v$ under the conditional law. Then
$\sum_v q_{gv}\le D_{\rm qry}$ and the average of $q_{gv}$ in any slot
is at most $3\delta$. With a specified translate in that slot
the average over prefixes is at most $3J_i\delta$.

\medskip\noindent
\emph{3. Comparing shared runs to independent ones.}
For two group computations on independent completions the
probability that they read a common remaining tree is at most
\[
       I(g,g')=\min\{1,\sum_v q_{gv}q_{g'v}\}.
\]
For independent uniform prefixes with the translates specified,
its mean is at most $3(\max_i J_i)D_{\rm qry}\delta$. When the prefixes
arise from different triples at the same random target, \eqref{eq:AB}
and Cauchy--Schwarz bound its mean by
$k^5(3(\max_i J_i)D_{\rm qry}\delta)^{1/2}$, since $I^2\le I$.
Within one triple the independent-prefix bound applies.
These estimates are $m^{-\epsilon/2+o(1)}$ or smaller.

For a duplicate, run the two computations of each affected slot
jointly on one completion, allowing them to share their own
information. Use independent completions for distinct
bundle-slot pairs. The probability of any intersection between
these pairs is bounded by adding the preceding estimates over
the $O(H^2)$ pairs of runs. This estimate averages over the
target. To justify the comparison for adaptive runs, answer
each new query with an independent tree and reuse its value
on every repetition by the same pair. On the first query
previously made by a different pair, the independent simulation
and a single common table may diverge. Until then they have the
same transcript. This gives a coupling with the stated error.
No assertion of independence conditional on avoiding an
intersection is used.
The duplicate shift is divisible by $P$ and therefore keeps
the prefix. The independent completions are shared within
a bundle only for runs of the same slot. With
$\alpha=3(\max_i J_i)D_{\rm qry}\delta$, an upper bound for the mean
coupling error is
\[
       O\big(H^2(\alpha+k^5\sqrt{\alpha})\big)
           =m^{-\epsilon/2+o(1)} .
\]

\medskip\noindent
\emph{4. Concentration without bounded differences.}
Use $\mu_g=\mathbb E\nu_g$, $B_i$ and $F_i$ of Theorem~\ref{localgap} under the
terminal conditional law. For two independently selected groups
in one slot the preceding independent-prefix estimate, now
averaged over translates, bounds the probability of intersection
by $3D_{\rm qry}\delta$. Coupling two runs on the same input table with
independent runs therefore bounds the variance of $F_i(r)$ by
$3D_{\rm qry}\delta$ for each frequency. To see this, write the conditional second moment as an
average of products for two independently drawn group indices
on a shared table. With independent tables that average becomes
the square of the conditional mean. Couple the two experiments
as in Step 3. The products agree until the first common query
to an unexposed tree and differ by at most one thereafter.
Thus their expectations differ by at most the intersection
probability, with no conditioning on the output energy. The identical
argument for two independent targets, each evaluated on its
own common completion, gives $\operatorname{Var}(Z)\ll H^2
(\max_i J_i)D_{\rm qry}\delta$. Here the two targets have independent
prefixes across runs, and dependence inside either run is
preserved. By Chebyshev and a union bound over $3QH=m^{o(1)}$
frequencies and slots, simultaneously
\[
          B_i(r)\le F_i(r)+o(1),\qquad Z\ge\mathbb E Z-o(1)
\]
with conditional probability tending to one. For example one
can take tolerance $m^{-\epsilon/8}$. All errors are uniform
over the terminal histories retained above.

\medskip\noindent
\emph{5. The spectral and coverage estimates.}
Fix a retained history $\mathcal H$. Write $Z$ for the missed
fraction with indexed inputs. Its value is defined even when
some translates intersect. In the independent simulation set
\[
 \mathcal C_{\mathcal H}=H^{-1}\sum_r B_1(r)B_2(r)B_3(r).
\]
This number is fixed by the history. It equals the mean single-triple
collision probability by the identity in \eqref{eq:X}. For a single
triple the three runs use independent completions and any three
resulting lower trees tile the suffix. The target average still
samples the prefixes bijectively. The probability that a bundle
hits a target is bounded by the sum of its one or two marginal
probabilities. Applying the product inequality in Step 4 of
Theorem~\ref{localgap}, then the coupling, gives
\[
 \mathbb E[Z\mid\mathcal H]\ge
 e^{-\lambda}-\lambda\mathcal C_{\mathcal H}
                 -O\big(H^2(\alpha+k^5\sqrt{\alpha})\big).
\]
In particular this estimate precedes any use of a realized energy.

Choose the measured slot $i$. Choose $j\in\{2,3\}$ different
from $i$, and let $l$ be the remaining slot. In slot $j$ the
origin of an unexposed group has the original tree law. Its
lower marginal is bounded by $8/Q$, even if the labels depend
on other trees. For an exposed origin use the trivial bound $Q$
in \eqref{eq:V}. Its proportion is at most $J/M$, so
\[
 \sum_{r\equiv h\bmod H}B_j(r)\le8+QJ/M=8+o(1).
\]
Use only $B_l(r)\le1$. The indexed form of \eqref{eq:T} counts
occurrences and divides by the cube of their number. It agrees
with the stated energy ratio on disjoint draws. Intersect the
concentration event from Step 4 with disjointness only now.
By \eqref{eq:U}, with $\tau=m^{-\epsilon/8}$,
\[
 \mathcal C_{\mathcal H}
 \le (8+o(1))H^{-1}\sum_h B_i^*(h)
 \ll \left(H^{-1}\sum_h B_i^*(h)^3\right)^{1/3}
 \ll (K_i/d)^{1/3}+\tau .
\]
This holds for all three choices on the same event. Combining it
with the two lower bounds for $Z$ and its conditional mean proves
\eqref{eq:AA}. No lower marginal estimate for the public slot was
needed.

Finally put $n=mR$, so the target group has order $n^3$.
Since every lower fiber has $H$ points, a missed fraction $Z$
forces at least a fraction $Z$ of the fibers to be defective.
Changing $o(n)$ labels can add only $o(n^3)$ mixed sums, since
each changed input belongs to $O(n^2)$ triples.

For the comparison with Corollary~\ref{templatebatch}, take
any quotient $\pi$ of $G$ with kernel $U$. This need not be the
lower-digit projection. Under the size and energy hypotheses
of that corollary, $|X|+|Y|+|Z_0|=O(n)$. The diagonal gives
$|B_0|^3\le E_3(B_0)=O(n^3)$, while $|U|^5=O(n^3)$ gives
$|U|=O(n^{3/5})$. Each quotient fiber has exactly $|U|$ points.
Consequently
\[
 |(X+B_0)\cup\pi^{-1}(Y)\cup Z_0|\le
 |X|\,|B_0|+|Y|\,|U|+|Z_0|
      =O(n^2+n^{8/5}+n)=o(n^3).
\]
It cannot contain all the holes when $Z$ stays bounded away from zero.

\end{proof}

\section{Exact alignment across translates}
One might remove local randomness by choosing a common function
of the lower target. The following deterministic test applies even
when the assignment sees all the tables. In this paragraph the
shifts can be arbitrary, subject to disjointness. They translate
one fixed table per slot, using either word above. We assume
$J_i\asymp R$.

\begin{thm}[Cost of a common target function]\label{alignedgap}
Let $U_{ij}(a)$ be the lifted point in slot $i$, translate $j$,
above $a+\sigma_{ij}\bmod N$, $a\in A_i$. Suppose for every
choice of the indices and inputs
\[
 \sum_i U_{ij_i}(a_i)
  =P\left(\sum_i(a_i+\sigma_{ij_i})\bmod N\right)
        +C_{j_1j_2j_3}.                                      \tag{13}\label{eq:Y}
\]
Then $\max_i K_i\gg k$. This holds for the cyclic lift with
carry, and for the product lift with carry-free labels. In the
product case one may also use any cyclic upper group of size
comparable with $k$.
\end{thm}
\begin{proof}
Regard $P$ as valued in the full group. If the identity was given
only for the upper output, adjoin the lower target to it.
Put $b=\lfloor k/2\rfloor$, $h=8^b$. If in any slot all shifts
agree modulo $h$, the projection to $8^j$ residues for $j\le b$
occupies at most $2^j$ residues. Its collision probability is
at least $2^{-j}$. By Lemma~\ref{dyad} these $b$ scales give $K_i\gg b$,
since $|S_i|^3/|G|\asymp1$.

Otherwise choose in two slots shift differences $\delta,\epsilon$
of 2-adic valuation below $3b$. Difference \eqref{eq:Y} in the two
indices. The left side cancels and the right shows that
$\Delta_\delta\Delta_\epsilon P$ is constant on the whole lower
group, by the mixed bijection. As $h$ is an integer multiple of
each difference modulo $N$, telescoping gives $\Delta_h^2P=C$
constant. Put $D(x)=\Delta_h P(x)$. Hence
\[
              P(x+qh)-P(x)=qD(x)+\binom q2 C
                       \quad(q\ge0).                          \tag{14}\label{eq:Z}
\]
Since $\Delta_h D=C$, we have $(N/h)C=0$.
In particular $C$ has power-of-two order.

Fix a translate triple. In slot $i$, flip the first free bit
after the cut, leaving its other free bits unchanged. The change
of the lower input is $qh\bmod N$ with $v_2(q)\le2$, and $q$
depends only on that input. For two targets $x,x'$ with this
input fixed, the left side of \eqref{eq:Z} is the same by \eqref{eq:Y}.
Consequently $q(D(x)-D(x'))=0$. This difference is in the
upper kernel. If that kernel has odd factors, note also that
$(N/h)(D(x)-D(x'))=0$ by \eqref{eq:Z} at $q=N/h$. Thus
$4D(x)=4D(x')$. Applying this in slots one and two shows
$4D$ is constant everywhere. Indeed, an intermediate tuple can
share the first input of one tuple and the second of the other.
It follows that $4C=0$, and $4P$ is affine with a common increment
on every coset of $h$, with $(N/h)4D=0$.

Group inputs by translate and first $3b$ bits. Within one group,
fixing the other two inputs in \eqref{eq:Y} shows that moving by $qh$
changes $4U$ by $q\cdot4D$. Two triples in the same ordered
triple of groups with equal lower sums therefore have equal
quadrupled full sums. A given lower sum splits into at most
four full sums, since the upper kernel is cyclic. The group
collision argument of Theorem~\ref{lists} before its final division now gives
$K_i\gg k-b$ in each slot. This argument also covers odd upper
orders, when multiplication by four is injective in the kernel.
\end{proof}

When two slots have odd shift differences, the argument works
with step one. In this case the first slot has a unit input
difference, so $D$ is determined by the first input, and the
second slot shows $2D$ is constant. More directly, a unit shift
difference in a slot other than the first gives an affine first
difference of $P$ by the mixed second-difference identity.
Varying the first input by an odd amount leaves this first
difference unchanged by \eqref{eq:Y}, killing its slope. It is constant,
so $P$ is affine on the entire cyclic lower group. Without
suitable shifts one cannot in general assert global affinity.
With just one translate per slot, arbitrary labels define a
target function by the mixed bijection.

\begin{cor}[Cyclic alignment is impossible]\label{cycalign}
In the cyclic lift of Theorem~\ref{alignedgap} with $H>2$, identity \eqref{eq:Y} is
impossible as soon as two slots have two distinct shifts
each. No energy hypothesis is needed.
\end{cor}
\begin{proof}
Fixing one translate triple and projecting \eqref{eq:Y} shows that
$P(x)$ reduces to $x$ plus a constant modulo $N$.
Take any nonzero shift differences $\delta,\epsilon$ in
the two slots and let
$h=2^{\max(v_2(\delta),v_2(\epsilon))}<N$. As in Theorem~\ref{alignedgap} the
mixed difference is constant. Since $h$ belongs to both
generated subgroups, telescoping yields $\Delta_h^2 P=C$
constant. Put $l=N/h$ and $D=\Delta_hP(x)$.
Going once around this coset gives
\[
             lC=0,\qquad lD+\binom l2 C=0.
\]
Thus $2lD=0$. But $D$ is a lift of $h$ and has order
$lH$ in the cyclic group of order $NH$, since $H$ is a
power of two. This forces $H\mid 2$, a contradiction.
\end{proof}
This uses the cyclic carry. For a product lift the increment
can have order $l$, so the energy argument of Theorem~\ref{alignedgap} is still
needed. Neither result excludes assignments in which the
dependence on the target varies with the translate triple.

\medskip
\section{Repair with a prescribed reserve}
We now leave the query model. Here $H$ is the size of the
upper group, with no need for $H=R^3$. Bounds denoted by $D$
in this section are fixed constants, independent of the query
budget $D_{\rm qry}$. The other two slots stay fixed. Each available lower position
may receive at most one label. This differs from the unrestricted
prescribed-target repair in \cite[Theorem 6]{SS}, where all summands
may be newly supplied.

Write $A,B,C$ for the current slots. Partition the targets outside
$A+B+C$ into $s$ nonempty groups $U_j$. Let $Z$ be unused first-slot
lower positions. Join $j$ to $z\in Z$ if there exists a single label
$u$ with
\[
                   U_j\subset z+Nu+B+C .
\]
Store one such label on the edge. Singleton groups are allowed.
For nonnegative weights $b$ on a finite group, $E_3(b)$ denotes
the sum of products of weights over the six positions of a collision.

\begin{thm}[Deterministic energy control under matching]\label{reserverepair}
Suppose the edges have nonnegative weights $x_{jz}$ with
$\sum_z x_{jz}=1$ for every $j$ and $b_z=\sum_jx_{jz}\le1$.
Then one can deterministically choose $s$ points $P$, using distinct
lower positions in $Z$, so that $(A\cup P)+B+C=G$ and
\[
                 E_3(P)\ll E_3(b)+s^3.                         \tag{15}\label{eq:P}
\]
The energy on the right is in $\mathbb Z/N\mathbb Z$.
In particular, for $n\asymp |G|^{1/3}$, an $O(n^3)$ bound for
the original slots persists when $s=O(n)$ and $E_3(b)=O(n^3)$.
If both contributions on the right of \eqref{eq:P} are $o(n^3)$, the
increase in first-slot energy is $o(n^3)$.
\end{thm}
\begin{proof}
Form the polynomial $Q(b)$ summing, over all lower collisions,
the product of $b_z$ over the \emph{distinct} positions used.
Its coefficients are nonnegative and it is affine in each variable.
We first prove $Q(b)\ll E_3(b)+s^3$. Group the six positions by
their equality pattern. Suppose $r$ indices occur once and $d$
other indices occur at least twice, so $r+2d\le6$. Fix the repeated
indices. Dropping distinctness between the resulting variables
enlarges the sum. The singleton variables give a signed convolution
of $r$ copies of $b$ evaluated at a specified target. If $r>0$,
Fourier inversion and H\"older bound it by
\[
             |\mathbb Z/N\mathbb Z|^{-1}
                 \sum_\chi |\widehat b(\chi)|^r
                 \le E_3(b)^{r/6}.
\]
For $r=0$ use one. The repeated variables cost at most $s^d$.
For $s\ge1$ the product is bounded by $s^3+E_3(b)$ by weighted
arithmetic-geometric mean. There are only finitely many patterns.
The empty case is immediate.

Use just the edges strictly between zero and one. On a cycle vary
weights alternately by $+t,-t$ as far as possible in either direction.
The column sums do not change. If there is no cycle, the leaves
of a nontrivial tree are columns, since a row with a fractional
entry has at least two. Use the alternating change on a path between
two leaves. The two endpoint sums vary oppositely, all other sums
remain fixed, and $Q$ is concave on this segment. Indeed the only
quadratic coefficient comes from products containing both endpoints
and is nonpositive. Choose an endpoint with no increase of $Q$.
A leaf column contains no integral one and exactly one fractional
edge, so a constraint becoming tight makes an edge integral.
Each step strictly reduces the number of fractional edges. At
termination there is one matched edge per row. The value of $Q$
is then exactly the energy of the selected lower positions. Projection
dominates the energy of their lifts. Apply the sixth-root triangle
inequality for the last two conclusions.
\end{proof}

For example, if $|Z|=O(n)$ with $E_3(Z)=O(H n^3)$, a fractional
matching with $\max_z b_z=O(H^{-1/6})$ suffices, since each full
energy monomial has degree six. The inequality tests a proposed
reserve. It does not assert such a matching for arbitrary holes.

If every unused position in $Z$ must receive a label, the remaining
ones can be filled at bounded additional cost whenever
$|Z|=O(n)$ and $E_3(Z)=O(Hn^3)$. Give each remaining point an
independent uniform label. A lower collision with identical
multisets contributes at most $6|Z|^3$ in total. In every other
collision one label has a nonzero coefficient of absolute value
at most three, so conditional on the others the chance of equality
is at most $3/H$. Use conditional expectations as in Proposition~\ref{sharpList}. This fills the reserve without disturbing coverage.

\begin{thm}[Online repair with fresh lower positions]\label{oneside}
Let $G$ be a finite abelian group with a quotient of kernel size
$H=o(n^2)$. Let $A,B,C$ be slots of sizes $O(n)$, with
$|B|,|C|\asymp n$, each injective in the quotient and of third
energy $O(n^3)$. Fix any constant $D$. For all sufficiently large
$n$, any sequence of at most $Dn$ requested targets, even chosen
adaptively, can be represented by adding at most one new point
per request to $A$, keeping it injective in the quotient and
leaving $B,C$ fixed. The first $j$ added points $P_j$ satisfy
\[
                         E_3(P_j)\ll_D j^3 .                  \tag{16}\label{eq:Q}
\]
The implicit constants also depend on the input bounds. Thus
$o(n)$ requests cost $o(n^3)$ additional energy in the first slot.
\end{thm}
\begin{proof}
Skip targets already represented. Given target $y$, test all
$x=y-b-c$ with $b\in B,c\in C$ whose quotient position is
absent from $A\cup P_j$. Choose one minimizing $E_3(P_j\cup\{x\})$,
breaking ties by a fixed order. We prove \eqref{eq:Q} by induction with a
constant $M\ge1$ to be chosen.

\medskip\noindent\emph{Availability.}
By the induction hypothesis and the triangle inequality,
$E_3(A\cup P_j)\ll_{D,M}n^3$. For any of the three current slots,
the projected energy is at most $H$ times the original energy,
by Cauchy--Schwarz on the $H$ possible sum lifts.
Write $f$ for the unnormalized Fourier transform of a projected
indicator and take norms with probability on the dual group.
Injectivity and Parseval give
\[
 \|f\|_2\ll_D n^{1/2},\qquad
 \|f\|_6\ll_{D,M} H^{1/6}n^{1/2},\qquad
 \|f\|_3\le\|f\|_2^{1/2}\|f\|_6^{1/2}.
\]
The number of excluded pairs is at most the projected mixed
representation count of the quotient target. By Fourier inversion
and H\"older it is $O_{D,M}(H^{1/4}n^{3/2})=o(n^2)$, uniformly
in the target. For fixed $M$ and sufficiently large $n$ at least
half the pairs are available.

\medskip\noindent\emph{Cost of one insertion.}
For $j=0$ the first energy is one. Write $E=E_3(P_j)$ for $j\ge1$.
Expand the energy increment by the positions occupied by the new
point. If at least two of the six positions are new, the old entries
are in a signed equation with at most four terms and fixed right
side. Each pattern contributes at most $E^{2/3}$ by Fourier inversion
and power means, including the all-new case since $E\ge1$.

For a single new position average first over all pairs $b,c$,
ignoring availability. Substitution of $y-b-c$ gives a signed
equation in five old points and one point from each of $B,C$.
With $g, g_B,g_C$ the indicator transforms on the full group,
the average for this pattern is bounded by
\[
 \int |g|^5\frac{|g_B|}{|B|}\frac{|g_C|}{|C|}
 \le E^{5/6}\frac{E_3(B)^{1/6}}{|B|}
 \ll E^{5/6}n^{-1/2}.
\]
Here $|g_C|/|C|\le1$. Restricting a nonnegative count to the
available half costs at most a factor two in the average.
The minimum total increment is at most the average total increment.
Hence it is at most
\[
 C_0(E^{2/3}+E^{5/6}/\sqrt n)
 \le C_0(M^{2/3}+\sqrt D\,M^{5/6})j^2,
\]
with $C_0$ independent of $M$. Choose $M$ so the coefficient is
at most $3M$, then take $n$ large enough for availability with this
$M$. This proves $E_3(P_{j+1})\le M(j+1)^3$ and closes the induction.
The last assertion follows by taking sixth roots before adding.
\end{proof}

When a family has $|G|\asymp n^3$, at most $O(n)$ holes suffice
for this algorithm. It can change the set of lower positions, unlike
Theorem~\ref{reserverepair}. The order $j^3$ in \eqref{eq:Q} is necessary from the diagonal
alone. The unrestricted repair of \cite[Theorem 6]{SS} already
handles this order of defects. The extra conclusions are the fixed
two slots, one-sided insertion, fresh positions and a bound at
every adaptive prefix.

\begin{cor}[Every fixed order $h\ge3$]\label{higherrepair}
Take $h$ slots as in Theorem~\ref{oneside} with the other $h-1$ slots of
sizes comparable to $n$, all $h$th energies $O(n^h)$ and
$H=o(n^{h-1})$. Then the same online rule, minimizing the $h$th
energy of the repair, maintains $E_h(P_j)=O_{h,D}(j^h)$ through
$Dn$ requests.
\end{cor}
\begin{proof}
Assume the bound $Mj^h$ at stage $j$. For each projected slot the
$L^2$ and $L^{2h}$ bounds are respectively $O(\sqrt n)$ and
$O(\sqrt n H^{1/(2h)})$, with constants allowed to depend on $M$.
Interpolation at $h$ uses weight $(h-2)/(h-1)$ on the latter bound.
Fourier inversion bounds the number of excluded tuples by
\[
 O_{h,D,M}\big(n^{h/2}H^{(h-2)/(2(h-1))}\big)=o(n^{h-1}).
\]
For a single occurrence of the new point, bound one of the fixed
normalized slot transforms in $L^{2h}$ by $O(n^{-1/2})$ and the
others by one in supremum norm. For $r\ge2$ occurrences, keep
the new point fixed and apply power means to the remaining
$2h-r$ old transforms. At $j\ge1$ the average increment over
available choices is at most
\[
 C_h'\big(E^{1-1/h}+ E^{1-1/(2h)} n^{-1/2}\big)
 \le C_h'\big(M^{1-1/h}+\sqrt D M^{1-1/(2h)}\big)j^{h-1},
 \qquad E=E_h(P_j).
\]
Choose $M$ so the coefficient is at most $hM$ and then take
$n$ large. This proves the induction as before. The $j^h$
identical pairs of tuples show the order is best possible.
\end{proof}

\section{Repairing whole families of targets}
Write $n=mR$, so $|G|=n^3$. For a fixed set $B$ and a defect set
$D_0$, define
\[
  t_B(D_0)=\min\{|X|:D_0\subseteq X+B\}.
\]
For a cyclic quotient map $\pi$ define the number of defective
fibers to be $|\pi(D_0)|$. These two statistics can be much
smaller than the number of holes.

\begin{thm}[One addition per translated batch]\label{batchgap}
Suppose $|B|,|C|\asymp n$, $E_3(B),E_3(C)=O(n^3)$.
Given up to $Dn$ shifts $x$ online, one can cover every
$x+B$ in $A+B+C$ by adding at most one point to $A$ per shift.
The added set after $j$ shifts has energy $O_D(j^3)$.
Here the slots are sets in the full group. For injectivity in
a prescribed quotient it suffices that at least a fixed positive
fraction of the candidates $x-C$ have unused lower positions at
each step.
\end{thm}
\begin{proof}
Skip a covered batch. Otherwise $x-C$ is disjoint from the
current first slot, since any one point of the intersection
covers the entire batch. Choose the candidate minimizing the
energy of the added set, subject to availability. For its
current energy $E$, patterns with at least two new entries
cost $O(E^{2/3})$ as in Theorem~\ref{oneside}. In a pattern with one new entry
the average over $c\in C$ costs at most
\[
     \int |\widehat{1_{P_j}}|^5|\widehat{1_C}|/|C|
                 \ll E^{5/6} n^{-1/2}.
\]
The integral uses dual probability. Restricting to a positive
fraction costs only a fixed factor. Starting at the first
insertion, the induction in Theorem~\ref{oneside} gives the claimed bound. Each
chosen $x-c$ works for all $b\in B$ at once.
\end{proof}

If $|A|\le C_0n$ and the quotient has order $\gg n^2$ with
ratio to $n^2$ tending to infinity, a bounded number of translates
of an injective $C$ makes availability automatic. Take more
than $2(C_0+D+1)n/|C|$ copies including the original. They can
be disjoint in projection since at each step $O(n^2)$ shifts
are forbidden. At most $(C_0+D)n$ candidates are ever excluded
at a step. The enlarged slot still has energy $O(n^3)$ by the
sixth-root triangle inequality. The repair then uses this
enlarged slot.

\begin{cor}[Structured residual criterion]\label{templatebatch}
In a group of order $n^3$, suppose three slots of energy $O(n^3)$
miss only targets contained in
\[
        (X+B_0)\ \cup\ \pi^{-1}(Y)\ \cup\ Z_0,
 \qquad |X|+|Y|+|Z_0|=O(n),\qquad E_3(B_0)=O(n^3).
\]
Here the quotient kernel $U$ satisfies $|U|^5=O(n^3)$.
Then one can complete the three slots with energy still $O(n^3)$
in each. In particular at $H\asymp k$ one may repair $O(n)$
entire lower fibers, with up to $O(nH)$ holes. A template $B_0$
of size $n$ permits as many as $n^2$ targets.
\end{cor}
\begin{proof}
Adjoin $B_0$, $U$ and zero to the second slot. The subgroup has
energy $|U|^5$. For each $y\in Y$ choose one lift $\tilde y$.
Use Theorem~\ref{batchgap} with the enlarged second slot and shifts in
$X\cup\{\tilde y:y\in Y\}\cup Z_0$. Pad the second and third
slots to size at least $n$ if necessary by adjoining a set of
size $n$ and energy $O(n^3)$. For existence, take $n$ independent
uniform points. In the six-index energy expansion, singleton
indices give probability $n^{-3}$ and patterns without a
singleton number $O(n^3)$. Repeated sampled points have
probability $O(1/n)$, so an admissible set exists. All sizes
are $O(n)$ by the diagonal. Apply the triangle inequality.
The completion here does not require distinct lower positions.
\end{proof}

The criterion changes the quantity to minimize. A positive
density of defects is still too large, since $O(n)$ translates
of a size $O(n)$ template cover at most $O(n^2)$ targets.
In fact $n$ random shifts of a fixed size-$n$ template give
$n^2-O(n)$ distinct targets in expectation, by summing the
expected pairwise overlaps. There is also a simple limit to
using Corollary~\ref{templatebatch} for arbitrary holes. Fix $L>0$. At most
$(n^3+1)^{2Ln+2}$ pairs of sets of size at most $Ln$ are
available. The probability that a uniform $j$-subset lies in
any of their sumsets is bounded by
\[
       (n^3+1)^{2Ln+2}(L^2/n)^j.
\]
This tends to zero if $j/n\to\infty$. The three pieces in Corollary~\ref{templatebatch}
are all contained in one sum of two sets of size $O(n)$, as
the proof shows. The gain over individual repair therefore
requires structure in the residual set.

\section{Experiments at fixed and variable positions}
\paragraph{Exact batch experiments.}
We used the binary round-robin word, four translates per
slot, $H=8$, and independent uniform shifts resampled on overlap.
Here $R=H^{1/3}=2$ and $J_1=J_2=J_3=4$, so the initial mean
number of mixed representations is $\lambda=4^3/8=8$.
For comparison, using $(R,R,R)$ gives one and the duplicated
choice $(R,2R,R)$ gives two. The first ensemble in
Theorem~\ref{localgap} allows fixed multiples of $R$, but its
limit requires growing parameters and a specified class of local
rules. We hold $H$ fixed and allow the repair to inspect the
whole set of omissions. These experiments compare repair procedures
and do not test the asymptotic local or adaptive bounds.

The original rows reconstruct the initial states of the
single-point experiments before any annealing. In the list rows
each translate receives two distinct random labels, with independent
fair choices between them. Here $n$ denotes the initial slot size
$4\cdot 2^k$, and the group has size $8^{k+1}$.
At each step we maximize the number of remaining holes covered
by a point $a$ with a fresh lower position, breaking ties by
least representative. We count the elements of $B+C$ without
multiplicity for this step. For the final representation counts
we restore multiplicities.

\begin{center}\small
\begin{tabular}{@{}rlrrrrrr@{}}
\toprule
$k$&Labels&Holes&First gain&Added&Counts&$K_A$ before&$K_A$ after\\
\midrule
6&Original&412&35&24&1--25&21.78&22.70\\
6&Lists&355&31&23&1--24&26.17&26.23\\
7&Original&3169&93&85&1--27&28.14&28.12\\
7&Lists&3146&101&82&1--27&34.69&32.45\\
\bottomrule
\end{tabular}
\end{center}
All four final mixed sums are surjective. For the two $k=7$
rows the added sets alone have energies $3\,640\,423$ and
$3\,265\,120$, respectively. The second and third slots are
unchanged. The final first-slot sizes are $597$ and $594$.
This greedy covering heuristic need not minimize energy or the
number of points. Its measured costs are finite checks, separate
from the guarantees of Theorem~\ref{batchgap}. The new points use additional
positions, so the experiment does not decide feasibility on
the original lower sets.

\paragraph{A fixed-position global search.}
To test what remains possible outside this query model, keep
the original four translates in each slot from the two original
rows of the preceding table. Write $K_i$ for the third energy ratio as
above. At each update remove the contributions of one input,
try each of its eight possible labels and minimize
$\sum_y w_{r(y)}$ with the contributions restored. Here $r$ is
the array of mixed counts, $w_0=10^{10}$ and
$w_{j+1}$ is the nearest integer to $\alpha w_j$ with half
rounded upwards. The parameter decreases in steps from $0.45$
to $0.001$. The first minimizing choice is taken in cyclic
order starting at the current label. We permute the slots and
the inputs within each slot at each sweep, using seed 17,
and keep the first assignment attaining the best hole count
observed at the end of a sweep. The objective uses global
counts and the lower positions remain fixed throughout.
The table reports the results \emph{before} any additional points.

\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$k$&Changed labels&Initial holes&Final holes&Bad fibers&
Initial $\max K_i$&Final $\max K_i$\\
\midrule
6&369&412&35&35&40.04&40.32\\
7&714&3169&1398&1398&56.63&56.72\\
\bottomrule
\end{tabular}
\end{center}
Thus the reduction in holes came with a slight increase in
the maximum slot cost. There was no concentration into fewer
lower fibers. A sweep that changes no input at one value of
$\alpha$ says nothing about optimality for the other scores.

\paragraph{Testing common templates.}
For each of the resulting triples use the second slot $B$ as
a common template. Repeatedly select a shift of $B$ covering
the most remaining holes, breaking ties by least representative.
For the two rows this used respectively 26 and 667 translates.
The template energies were $512\,154\,286$ and $4\,249\,380\,812$.
For comparison, the templates $B\cup C$ used 20 and 544 shifts.
These are upper bounds, with no guarantee of minimality. In
particular this experiment does not demonstrate an asymptotic
improvement over one shift per hole.

Allowing fresh first-slot positions and using the larger set
$B+C$ as in the first experiment gives a different test.
It fills all the holes using six and sixty additions respectively,
with final mixed ranges 1--24 and 1--27. The first-slot energies
become $393\,006\,136$ and $5\,161\,723\,838$. This is an
improvement on applying the same greedy repair directly to the
starting labels. It is not completion at fixed positions.

\paragraph{The remaining construction problem.}
For the random lower system a successful assignment must evade
the local-information bound. Exact alignment as in \eqref{eq:Y} is also
too restrictive. A concrete weaker objective than zero omissions
is to arrange bounded energy and force all exceptions into
$O(n)$ translates of one size-$O(n)$ template of bounded
normalized energy. The results above give no such assignment.

\paragraph{Distance to an additive basis.}
The companion paper \cite{SB} gives an independent offline repair argument.
Writing $n=|G|^{1/3}$, its sufficient scales are $O(n\log n)$
arbitrary holes or $O(n\log n/\log(2+H))$ defective fibers of
size $H$ when $H^{5/3}\le n$. These statements allow new
positions in all slots. No step in the adaptive-query theorem
uses those results. At fixed multiplicity a constant missed
fraction corresponds to order $n^3$ holes. Neither the finite
experiments nor the query bound provide a construction attaining
the sufficient scales.

\section*{Data and reproducibility}
The companion archive \texttt{LocalInformation-Supplement.zip}
is intended for the same repository record as this article.
The \texttt{Batch} directory contains the starting instances,
search, logs and verification for the fixed-list comparisons.
The \texttt{Adaptive} directory contains the variable-position
inputs and certificates. Run the checkers as specified in the
archive README. The certificates check the stated runs, without
claiming optimality of the search.

\section*{Formal verification in Lean}
The supplement \texttt{LocalInformation\_Lean.zip} contains the Lean~4.29.0
sources, build instructions and axiom reports.
\texttt{Local.lean} verifies the carry calculation in
Theorem~\ref{carrypair}. For Theorem~\ref{oraclebound} it bounds
the disclosure cost given the heavy-read inequalities, proves
the squared collision estimate using \eqref{eq:AB}, and constructs
one oracle realizing any family of transcripts with disjoint
read sets. The probability estimates giving \eqref{eq:AB} and
the asymptotic omission bound remain in the mathematical proof.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.

\end{document}